\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,booktabs,microtype}
\usepackage[left=25mm,right=25mm,top=24mm,bottom=24mm,headheight=15pt]{geometry}
\usepackage{fancyhdr,xcolor}
\definecolor{ink}{HTML}{184961}
\usepackage[colorlinks,allcolors=ink,pdfauthor={Atsuo Sadahiro},pdftitle={The second maximum for primitive sets with additive relations and no doublings}]{hyperref}
\newtheorem{thm}{Theorem}
\newtheorem{lem}[thm]{Lemma}
\newtheorem{prop}[thm]{Proposition}

\newcommand{\ph}{\varphi}
\newcommand{\R}{\mathbb R}
\begin{document}
\begin{center}
{\color{ink}\Large\bfseries The second maximum for primitive sets\\[3pt]with additive relations and no doublings\par}
\vspace{8pt}
Atsuo Sadahiro\\[2pt]
{\small\href{https://orcid.org/0009-0007-0245-0426}{ORCID 0009-0007-0245-0426} $\cdot$ Version 2 $\cdot$ 27 December 2026}
\end{center}
\begin{abstract}
Consider $t+1$ distinct positive integers of greatest common divisor one, with no pair $x,2x$, whose internal equations $a+b=c$ have rank $t$. We determine the second largest distinct value of the maximum of such a set. For every $t\ge10$ it is $F_{t+1}+F_{t-10}$, attained by a unique set. The sharp ratio to the maximum over all orders $t\ge6$ is $145/149$, attained only at order eleven. The proof uses the first-maximum theorem of a companion manuscript. A projection onto a two-dimensional kernel rules out three mutually orthogonal families of relations. The remaining case forces a signed Fibonacci recurrence. Two consecutive terms coincide with existing summands and determine the unique seed of order ten. Finite computations check small orders and local Gram determinants. We also give the sharp uniform bound on the normalized maximum with several representations from order seven onward.
\end{abstract}

\section{Two extremal families}
Call a set $V$ as in the abstract \emph{admissible of order $t$}. Rank is over $\R$ and refers to the rows $e_a+e_b-e_c$ indexed by sums in $V$. We count unordered representations. Write $F_0=0$, $F_1=1$, $F_{j+2}=F_{j+1}+F_j$ and $\ph=(1+\sqrt5)/2$. Denote by $P(V)$ the set obtained by adjoining the sum of the two largest members. This preserves admissibility and raises the order by one. The new coordinate adds one independent equation, and half its value lies strictly between the two largest old values.

By the first-maximum theorem \cite[Theorem 1]{P2}, for $t\ge6$ the unique maximizing set and its maximum are
\[
 E_t=P^{t-6}(\{1,4,5,6,7,9,13\}),\qquad
 L_t=13F_{t-5}+9F_{t-6}.
\]
Write $R_t$ for the largest $\max V$ with $V\ne E_t$.
\begin{thm}\label{main}
For $t\ge10$,
\[
 R_t=B_t:=F_{t+1}+F_{t-10}.
\]
The unique attaining set is $P^{t-10}(W)$, where
\[
 W=\{3,10,13,16,19,23,33,35,54,56,89\}.
\]
For $t=6,7,8,9$ the values of $R_t$ are $11,20,33,53$, respectively. Over all $t\ge6$ the largest ratio $R_t/L_t$ is $145/149$, attained only for $t=11$.
\end{thm}
Throughout, we rank distinct values of $\max V$. The transition at order ten is visible in the two sums $89=33+56=35+54$. Appending one integer to an order-nine runner-up gives at most $53+35=88$. The order-ten set thus requires a separate explanation. Section~\ref{close} derives it from two forced sums and gives the third distinct values at orders twelve and thirteen.

\paragraph{Relation to earlier bounds.}
Freitas, Friedland and Porta \cite{FFP} give a bound on relative magnitudes in homogeneous integer systems. Here each row has absolute sum three and the kernel is one-dimensional, giving $\max V/\min V\le2^t$. The minimum can exceed one, as in $W$. The Fibonacci estimate $(\max V)^2\le F_{2t+1}$ in \cite{P1} controls the primitive scale. The companion manuscript \cite{P2} determines $E_t$ and $L_t$. We use its determinant reductions explicitly below. The present problem asks what remains after removing $E_t$. At the lower threshold a collision that was excluded in the first-maximum proof produces the entire second family.

\section{Two determinant reductions}
A basis of additive rows has a primitive positive null vector given by the values. Its signed maximal minors are a nonzero integral multiple of that vector. We use two square matrices. The first deletes the maximum column from a basis. The second takes a basis on $t$ values with largest two $M>N$ and appends $S=e_M+e_N$. The absolute determinant of the second matrix is a positive multiple of $M+N$, by expansion along $S$.

\paragraph{Revision and proof dependencies.}
A path of $r$ rows contributes $F_{r+1}^2/\ph^{2r}$ to the normalized squared determinant. Version 1 repeated an incorrect upper bound $9/\ph^6$ for all $r\ge3$. The correct bound $25/\ph^8$ is attained at four, as noted in \cite[Sec.~3]{P5} and \cite[Sec.~3]{P6}. It exceeds $0.528$, so numerical substitution would not prove Lemma~\ref{cost}. We instead apply the first-maximum theorem to the values remaining after just one reduction. We use Theorem~1 of \cite{P2}, with the path correction just described, and the connected estimates and initial overlap classification of its Section~2. Neither the second-maximum theorem nor its equality statement has changed.

\paragraph{Connected estimates.}
Rows meet when their inner product is nonzero. Call the components of this graph colors. Write $H_k$ for the Gram determinant of $k$ independent rows and call $H_k/\ph^{2k}$ their cost. Long rows have squared length three, short rows two. For a connected family of size $k$ containing a short row, each inverse Gram diagonal is at least $F_{2k-1}/F_{2k+1}>\ph^{-2}$ by \cite[Sec.~2]{P2}. Thus adjoining a row to give a connected extension strictly decreases cost, by the Schur complement at that row.

\paragraph{One deletion.}
In either square matrix, denote the deleted maximum by $z$ and the order by $s$. In the second matrix we first adjoin $z=M+N$ and choose the new equation $M+N-z$ along with the given basis. Thus $s=t$ and the sole short row is $S$. Put $c=19/25$. For $n\ge6$,
\[
 L_n<c\ph^n
\]
by the values 13 and 22 at orders six and seven, then addition.

Join rows of different colors sharing a column. Orthogonality forces exactly two shared columns with cancelling products. By the initial overlap classification in \cite[Sec.~2]{P2}, each nontrivial component of this new graph is a path or a three-leaf star. We record precisely the consequences needed here.
\begin{itemize}
\item A path of $r\ge2$ rows uses $r$ shared columns which occur nowhere else. On these columns the block is tridiagonal with diagonal one after row sign changes and opposite off-diagonal products $-1$. Its absolute determinant is $\Delta=F_{r+1}$. The ratios $f_r=F_{r+1}/\ph^r$ satisfy $f_{r+2}=\ph^{-1}f_{r+1}+\ph^{-2}f_r$. As $f_3<f_4<f_2$, we have $f_r^2\le4/\ph^4$ for $r\ge2$ and $f_r^2\le25/\ph^8$ for $r\ge3$.
\item For a star, orient its center on the shared columns as $(1,1,1)$ by column signs. Orient its three leaves as the three cyclic differences there. Restore $z$ before summing the leaves. Their three outside labels are distinct, since the center and any two original leaves use at least five labels. Their sum, after sign choices, cancels the central columns and is an additive row up to sign, since it annihilates the positive values. Replace one leaf by this sum, an invertible integral row operation. Delete the center and the other two leaves on $r=3$ columns, with $\Delta=3$. The squared factor is $9/\ph^6$.
\end{itemize}
In both cases restore the deleted maximum in the original equations and keep it among the surviving values. The other rows avoid the removed columns and retain full admissible rank on the remaining labels. The gcd $g$ of these labels divides $\Delta$, since multiplying the deleted equations by the block adjugate gives $g\mid\Delta v$ for every original value $v$, and the original gcd is one. If $r<s$, division by $g$ therefore gives an admissible set of order $s-r$, necessarily at least six by the small cases in \cite{P2}. Hence
\begin{equation}\label{proper}
 \frac{z^2}{\ph^{2s}}\le
 \frac{\Delta^2 L_{s-r}^2}{\ph^{2s}}
 <\frac{4c^2}{\ph^4}<0.338<1/\sqrt5 .
\end{equation}
This bounds the value itself. We do not assume that its cofactor multiplier is one.

\begin{lem}\label{multi}
If the maximum $m$ of an admissible set of order $s\ge6$ has two representations, then $m\le F_{s+1}$. If $m\ge5^{-1/4}\ph^s$, then $s$ is even and the other values, in some order, are
\[
 \big|F_{s+1-j}+\epsilon(-1)^{j+1}F_j\big|\quad(1\le j\le s),\qquad \epsilon\in\{1,-1\}.
\]
\end{lem}
\begin{proof}
Include the two representations in a basis, giving disjoint short rows in the first matrix. Assume $m^2/\ph^{2s}\ge1/\sqrt5$. If the row-column incidence graph is disconnected, each component is square and invertible. Restore $m$ to each component and divide by its gcd. A block of size $n_j$ gives an admissible set of order $n_j$, since the rows remain independent. If $g_j$ denotes its gcd before division, then $\gcd_j g_j=1$ and every $g_j$ divides $m$. Thus $m=\operatorname{lcm}_j(m/g_j)\le\prod_j L_{n_j}<c^2\ph^s$, contradicting $c^4<1/\sqrt5$.

If there is only one color, choose a shortest path between any two short rows, minimizing over all such pairs. This path has no chords and only long internal rows. With $r$ vertices its tridiagonal Gram determinant is $F_{2r}$, by expansion from the first end. Hence its cost is strictly below $1/\sqrt5$ by Binet's formula. Connected extension and the cofactor bound give a contradiction.

With several colors and connected incidence there is an overlap. By \eqref{proper} it must exhaust the matrix. A star removes only three columns and $s\ge6$.

Thus the entire matrix is a path, with the two short rows at its ends. The absolute determinant is $F_{s+1}$ and its half is below the threshold (check $s=6,7$ and add), so $m=F_{s+1}$. Orient the first row as $(1,1)$ and use row and column signs successively to make internal triples $(-1,1,1)$. Cancellation gives the last pair $(-1,1)$. The signed values satisfy
\[
 w_1+w_2=m,\qquad w_{j+1}=w_{j-1}-w_j\ (2\le j<s),\qquad w_{s-1}-w_s=\pm m.
\]
Substitution and invertibility give the formula. For odd $s$ reflected positions have equal absolute values. For even $s$ reflection interchanges the signs $\epsilon$. Finally $F_{s+1}/\ph^s>5^{-1/4}$ follows from $s=6,7$ and the recurrence.
\end{proof}

\begin{lem}\label{cost}
For the second matrix with $t\ge11$ and $M+N\ge B_t$, the Gram graph is connected. Every connected subfamily containing $S$ has $H_k>0.528\ph^{2k}$.
\end{lem}
\begin{proof}
At $t=11,12$ use $B_t=145,234$, respectively, and then add the unsquared inequalities to get $B_t^2>0.528\ph^{2t}$. The incidence graph is connected. Otherwise a square block avoiding $S$ would annihilate a positive vector, contradicting nonsingularity. If there are two or more colors, some overlap therefore exists. By \eqref{proper} with $z=M+N$, it cannot leave even one other column of the square matrix. A star cannot exhaust $t\ge11$ columns. An exhaustive path has two endpoints whose only available columns are their shared pairs, since every other path column is already shared on its designated edge or two consecutive edges. Both endpoints would have to be short, whereas only $S$ is short. This proves connectivity for every basis. Extending a connected subfamily containing $S$ to the whole matrix now proves the claim.

\end{proof}

\paragraph{A sharp uniform consequence of Lemma~\ref{multi}.}
For any multiply represented maximum $m$ at order $s\ge7$,
\begin{equation}\label{sharp}
 \frac{m^2}{\ph^{2s}}\le \frac{89^2}{\ph^{20}},
\end{equation}
with equality exactly for $W$ at order ten. Indeed the right-hand side exceeds $1/\sqrt5$. At orders seven and nine, use the bounds 21 and 55. At order eight the value 34 would force, for either sign in Lemma~\ref{multi}, the sorted set
$\{2,6,8,10,12,14,20,22,34\}$ of gcd two. Thus $m\le33$ there. All three normalized bounds are strict. At order ten both signs give $W$, verified in Section~\ref{close}. For larger orders use $m\le F_{s+1}$ and the convex recurrence for $f_s$, starting at ten and eleven with $144^2/\ph^{22}<89^2/\ph^{20}$. The lower endpoint matters, since $13^2/\ph^{12}>89^2/\ph^{20}$ at order six.

\section{Small orders and the induction}
The following finite results use the search described in the appendix. The last column counts sets attaining the second value. The search bounds for the first three orders use \cite[Theorem 1]{P2}.
\begin{center}
\begin{tabular}{rrrr}
\toprule
Order & Maximum & Second value & Count\\\midrule
6&13&11&1\\7&22&20&2\\8&35&33&1\\9&57&53&2\\10&92&89&1\\\bottomrule
\end{tabular}
\end{center}
For orders six through eight enumerate up to the first maxima. At order nine Lemma~\ref{multi} excludes any multiply represented maximum above $50$. A unique maximum can be removed, since its column occurs only once and its value is recovered as a sum. Rank drops by one and the gcd is unchanged. Extending the 443 order-eight sets once gives second value $53$, attained by adjoining $(20,33,53)$ or $(22,31,53)$ to $E_6$. Two extensions from order eight give at most $86$ outside $E_{10}$.

At order ten a multiply represented maximum at least $89$ forces $W$ by Lemma~\ref{multi}. Its rank is also verified in Section~\ref{close}. For a unique maximum at least $89$ with a multiply represented predecessor, the two largest predecessor values $m>n$ satisfy
\[
 45\le m\le50,\qquad 89-m\le n<m .
\]
Here $m$ is the predecessor maximum and $n$ is its second largest member. The value $n$ occurs in at least two additive rows. Otherwise deleting it and its only row preserves primitivity by reconstruction as a sum or difference, contrary to $m>L_8$. Zero occurrences would contradict rank and positivity. The search finds no such predecessor.

For $t\ge11$ the sets $P^{t-10}(W)$ have maxima $B_t$ by the initial pair $89,145$. The differences $L_t-B_t$ start at $3,4$ and stay positive. Suppose inductively that there is a nonstandard set reaching at least $B_t$. Its maximum is uniquely represented by Lemma~\ref{multi}. Remove it, leaving $M>N$ at the top. We have $M+N\ge B_t$. If the predecessor is standard, using any pair other than its largest two gives at most $L_{t-1}+L_{t-3}$. If $M$ is uniquely represented and removing it gives a standard set while the predecessor is nonstandard, then $M+N\le2L_{t-2}+L_{t-4}$. Both bounds are below $B_t$ by checking $11,12$ and adding.

When both predecessors are nonstandard and $M$ is uniquely represented, the bound at $t=11$ is $89+53<145$. Thereafter induction gives $M+N\le B_{t-1}+B_{t-2}=B_t$, with equality forcing the unique preceding runner-up and its top pair. It remains to prove the following assertion.
\begin{prop}\label{target}
If $t\ge11$, a predecessor of order $t-1$ with $M+N\ge B_t$ and two representations of $M$ must have $t=11$ and equal $W$.
\end{prop}

\section{A separation obstruction}
We work under Proposition~\ref{target}'s hypotheses, writing coordinate labels for unit vectors. Use the second matrix. In any additive basis every column other than $M$ occurs at least twice. Otherwise deletion as above gives $M+N<2M\le2L_{t-2}<B_t$. The last inequality follows at $11,12$ and by addition. A zero column is impossible because the kernel is spanned by a strictly positive vector. Any specified independent additive rows can be extended to a basis.

For a connected family containing $S$, adding a long row with inner product column $w$ and current Gram matrix $G$ multiplies the determinant by $3-w^TG^{-1}w$. Individual multipliers bound the joint multiplier by their product. Distinct additive rows have inner products of magnitude at most one, since two shared labels with fixed relative sign determine the third. A row meeting two existing rows has multiplier at most $5/2$, by projection onto their signed sum. For two orthogonal rows this improves to $7/3$. In the finite tests we relax the cutoff to $0.527$, retaining a superset of the necessary cases. We reserve $0.528$ for the long recurrence where the weaker bound would be insufficient. For $k=4,\ldots,8$ the two lists of minimum integer determinants are
\[
\begin{array}{c|rrrrr}
 k&4&5&6&7&8\\ \hline
 0.527&25&65&170&445&1164\\
 0.528&25&65&171&446&1166
\end{array}
\]
The local arguments below may use the first row even when the second is stronger.

Put $d=M-N$. If $d$ is absent, $M,N$ each have two representations. Taking two for each together with $S$ gives $H_5\in\{54,60,64\}$ by the sixteen cross-overlap patterns of \cite[Section 4]{P2}. Their positive determinants justify basis extension. Hence $d$ is present. Take
\[
 D=N+d-M,\quad X=x+y-M,\quad Y=u+v-N.
\]
Here $d<x,y<N$, and $Y$ exists since $N$ occurs twice. In order $S,D,X,Y$ the Gram matrix is
\[
 G=\begin{pmatrix}2&0&-1&-1\\0&3&1&h\\-1&1&3&j\\-1&h&j&3\end{pmatrix}.
\]
If $Y$ uses $d$, then $h=0$ and $j=0$ since a shared summand forces $2d$. Otherwise $h=-1$ and $j=0$ or $1$. The latter gives $24$, so only $28$ and $31$ remain. Testing the four inner products for a fifth row shows that a row meeting $S$ is possible only at $31$ and then must be orthogonal to $D$. But any further representation of $M$ or $N$ avoids $d$ in the $31$ case and meets $D$. Thus neither top column recurs.

Some further row must meet $X$. Otherwise the only additional use of $x,y$ is their unique difference row, required by the column condition. Delete the two columns with $X$ and that row, retaining $M+N$ in the augmented set. The restriction has absolute determinant two, so the same gcd argument as in \eqref{proper} gives $(M+N)^2/\ph^{2t}<4c^2/\ph^4$. This is impossible. The same argument applies to $Y$ at $28$.

\begin{lem}\label{sep}
Remove $S,D,X,Y$ and columns $M,N$, leaving a matrix $A_0$. There cannot be three nonzero pairwise orthogonal nonnegative vectors such that each Gram component of $A_0$ meets at most one of them.
\end{lem}
\begin{proof}
The removed columns vanished on the remaining rows, so $A_0$ has $t-4$ independent rows on $t-2$ columns. Its two-dimensional kernel contains the restricted positive value vector $v$. If $Q_j$ projects onto the row space of component $j$, the kernel projection is $Q=I-\sum_j Q_j$. For two of the proposed vectors $p,q$,
\[
 \langle Qp,Qq\rangle=\langle p,q\rangle-\sum_j\langle Q_jp,Q_jq\rangle=0.
\]
Each projection is nonzero since $\langle Qp,v\rangle=\langle p,v\rangle>0$. Three such projections are impossible.
\end{proof}

\paragraph{Exclusion of $28$.}
Additional contacts with $D,X,Y$ are all necessary, the first because $d$ must recur. The four-entry test gives single-contact determinants $72,71,71$. A multiple contact gives $67$ and meets $D$ and one of $X,Y$. The missing contact then gives $H_6\le67\cdot71/28<170$. We thus have three distinct single contacts. Orient each positively at its contact. Of the 27 choices of their mutual inner products, only mutual orthogonality survives, with $H_7=460$. No subsequent connected extension can meet two previous rows since $460(5/2)<0.527\ph^{16}$ and cost cannot increase. A single contact with one of the first four gives at most $1140$ when added directly to the seven. Removing the first four therefore leaves three separate trees. Apply Lemma~\ref{sep} to $e_d,e_x+e_y,e_u+e_v$.

\paragraph{A forced difference at $31$.}
Write $Y=d+a-N$. If no further row uses $d$, delete $d,N$ and $D,Y$ from the additive system. The gcd of the remainder divides two since $M-a=2d$. Thus $M+N<4L_{t-3}<B_t$, by the initial comparisons and addition. Set $b_1=|a-d|$. If it is absent, an extra row using $d$ avoids $a$. Testing restrictions to the six existing columns gives only the inner products $(0,1,0,1)$ up to sign, with $H_5=70$. A row meeting $X$ must now have inner products $(0,0,1,0,0)$ up to sign, giving $176$. Since $176(5/2)<0.527\ph^{14}$, only single contacts are possible thereafter. A later use of $d$ would meet both $D,Y$. A use of $a$ meets $Y$, and a contact with $e_x+e_y$ meets $X$. Either starts a new component after deleting the first four rows. Components cannot merge. Lemma~\ref{sep} now applies to $e_d,e_a,e_x+e_y$. Hence $b_1$ exists.

\section{The start of the recurrence}
Since $d+a=N$, equality $a=d$ is impossible. Equality of $b_1$ with $a$ or $d$ would give a doubling. Put $\epsilon=\operatorname{sign}(a-d)$ and $Z=d-a+\epsilon b_1$. We use the following rank observation from \cite[Lemma 4]{P2}. When $k$ selected rows including $S$ use $k+1$ columns and new columns remain, the remaining rows restricted to the old columns have rank at least two. Indeed, there is one more remaining row than new columns. With rank at most one, independence requires the new columns to be independent and their span disjoint from the old contribution. The positive value vector contradicts this by giving a column relation.

\paragraph{If $b_1$ is a summand in $X$.}
Then $b_1>d$, $a>2d$, and the summands are $U=b_1,W'=3d$. The five rows $S,D,X,Y,Z$ give $76$. The nonzero restrictions to old columns, up to sign, are
\[
\begin{array}{c|rrrr}
 &U&W'&U-W'&a+U-W'\\\hline
 H_6&177&188&197&196
\end{array}
\]
The last forces $a=2d$. The single types cannot coexist since $177\cdot188/76<445$. Thus a pair row $P_0$ and a single row $Q_0$ are required by rank. Orient as displayed. For mutual products $-1,0,1$ the determinants are $335,453,419$ with $U$ and $430,486,390$ with $W'$. The rows must be orthogonal, sharing the new column $z$ of $P_0$, with $Q_0$ using a further new column $w$.

No subsequent row can meet two orthogonal previous rows since $486(7/3)<0.527\ph^{16}$. The pair type is unique. Another single meets $X$ and must be orthogonal to $P_0$, which is orthogonal to $X$. This fixes the second shared column $z$ and its relative sign, giving $Q_0$ again. Only $z,w$ are accessible. Using just $z$ meets both rows. Using both meets $P_0$ and requires orthogonality to $Q_0$. Using just $w$ meets $Q_0$. Rank requires the pair and the single, which must be mutually orthogonal since the new pair is orthogonal to $Q_0$. As before the pair fixes a fresh column and the single must share it with fixed relative sign and use one more fresh column. This repeats indefinitely. If no new columns remain, no long row fits on two accessible labels. Both alternatives are impossible.

\paragraph{If $b_1$ is distinct from $x,y$.}
Now $H_5=81$. Fix a basis containing these additive rows. We claim that subsequent rows avoid $d$ and, whenever they use $a$, have coefficient at $b_1$ equal to $\epsilon$ times that at $a$. Test the columns $M,N,d,a,x,y,b_1$ for each sign. The only surviving restriction using both $d,a$ is $-\epsilon d+\epsilon a+b_1$, whose value is $2b_1$. The other violations $F$ are orthogonal to $X$. The following table adds a required row $R$ meeting $X$. Entries in the last column name all possible single contacts of the next connected extension.
\begin{center}
\begin{tabular}{rllc}
\toprule
$H_6$& Inner products of $F$ up to sign & $H_7$ after $R$ & Contacts\\\midrule
170 & all surviving violations at 170 & none & ---\\
179 & $(0,1,0,1,0)$ &448& $Z,R$\\
180 & $(0,0,0,1,-1)$ &451& $R$\\\bottomrule
\end{tabular}
\end{center}
In both surviving cases $R$ has inner products $(0,0,1,0,0,0)$ up to sign, so it avoids $d,a,b_1$. No subsequent multiple contact is possible since $451(5/2)<0.527\ph^{16}$. In particular further rows avoid $d,a$ by testing against $D,Y$. At $451$, $F$ avoids $b_1$ and no later row can meet $Z$. Thus $b_1$ occurs only once.

At $448$, write $u=\epsilon b_1$ as a signed coordinate, meaning that its basis vector carries the sign of its value. The restriction gives $F=d-u-c$ with a fresh signed column $c$. Since $R$ is orthogonal to $F$, it avoids $c$. A second use of $c$ is necessary and must be orthogonal to $F$, forcing $T=u-c-e$ for a signed label $e$. It cannot use $x,y$ since it would meet $X$ as well as $Z$. This pair is unique, and no subsequent row can use either $u$ or $c$ alone because it would meet $F$.

Delete $M,N,d,a,|u|,|c|$ and the six additive rows $D,X,Y,Z,F,T$. The remaining $m=t-6$ values have rank $m-1$ and gcd $g$. After division $m\ge7$ by the small cases. We have
\[
 M=x+y=3d+u,\qquad e=2u-d,\qquad 2M=7d+e.
\]
Thus $g\mid7d$, and substitution gives $g\mid7$ by primitivity. Appending the largest pair sum after division gives $M\le gL_m$. Hence $M+N<14L_m<B_{m+6}$, starting with $308<379$ and $490<613$. This proves the claim.

For either sign write $u=\epsilon b_1=a-d$. If no further row uses $a$, delete $M,N,d,a$ and the four selected additive rows. The same argument with $M=3a-2u$ gives $g\mid3$ and $M+N<6L_{t-4}<B_t$ (start at $132<145$ and $210<234$). Consequently we have
\[
 u_0=a,\quad u_1=a-d,\quad u_2=2a-d,\qquad
 T_1=a-d-u_1,\quad T_2=a+u_1-u_2.
\]
Here $T_1=-Z$, and $T_2$ is unique by the relative signs.

If $|u_2|=x$ after exchange, then $x>d$ forces $a>d$ and $u_2=x$. We obtain $H_6=185$. Restrictions to $x,y,b_1$ give only $x-y,x-y+b_1,y$, with determinants $474,484,451$. The first two have mutual product two. The first and third give at most $474\cdot451/185<1164$. The second and third have mutual product $-1$ giving $968$. The restrictions have rank at most one, contrary to the rank observation since $t>7$. Thus $|u_2|$ is fresh and $H_6=209$.

\section{The two free coordinates}
Suppose $i\ge2$ and we have the connected rows
\[
 S,D,X,Y,T_1,\ldots,T_i,\qquad T_j=u_{j-2}+u_{j-1}-u_j\quad(j\ge2).
\]
Write $k=i+4$. These rows use $k+2$ distinct absolute labels. The only old columns accessible to further rows are $x,y,U=u_{i-1},V'=u_i$. This holds at $i=2$ by the previous section. We will test every further row using $U$. Once the only possibility is a fresh recurrence row, it meets $T_{i-1}$ and the signs on the two summands determine the third label uniquely. All other rows then avoid $U$, which proves the induction step.

\paragraph{The recurrence cannot stop.}
If no further row uses $U$, retain only $x,y,V'$ among the old columns. As in \cite[Section 6]{P2}, remove $r=i+3$ columns and the $r$ selected additive rows. The remaining $m=t-r$ values have rank $m-1$ and gcd $g$, with $m\ge7$ since at least three labels remain. Back substitution gives
\[
 M=(-1)^{i+1}(F_r U-F_{r-1}V').
\]
Indeed at $i=1$ this reads $M=3a-2u_1$. Since $g$ divides $M=x+y$ and $V'$, we have $g\mid F_rU$. Reversing the recurrence gives $g\mid F_r$ by primitivity. Divide by $g$ and append the largest pair sum. Then $M\le gL_m$ and
\[
 \frac{M+N}{\ph^t}<2\frac{F_r}{\ph^r}\frac{L_m}{\ph^m}
 \le 2\frac{5}{\ph^5}\frac{22}{\ph^7}<\sqrt{0.527}.
\]
Both normalized sequences are convex combinations of their preceding two terms, so the initial comparisons suffice.

\paragraph{The kernel formula.}
Let $A_1$ denote the $k$ rows on the $k+2$ old columns. The homogeneous system $A_1z=0$ includes $S$. Its solutions differ from the actual value vector, on which $S$ is positive. With parameters $m,h$ they are
\[
 (M,N,d,a)=(m,-m,2m,-3m),\quad u_j=-F_{j+4}m,\qquad
 x=m/2+h,\quad y=m/2-h.
\]
The two coefficient vectors are orthogonal with squared lengths $F_kF_{k+1}+1/2$ and $2$, using $\sum_{j=1}^k F_j^2=F_kF_{k+1}$. Deleting $M,x$ leaves a minor of absolute value one by successive substitution. Reducing that minor to the identity gives $[I,B]$ after a column permutation. The equality $\det(I+BB^T)=\det(I+B^TB)$ identifies the Gram determinant with that of the kernel basis for free coordinates $M,x$. The change to $m,h$ has determinant one. Thus
\[
 H_k=2F_kF_{k+1}+1.
\]
For a new row evaluating to $\alpha m+\beta h$ on these old coordinates with $\ell$ fresh entries, projection onto the orthogonal complement gives multiplier
\begin{equation}\label{projection}
 \ell+\frac{\beta^2}{2}+\frac{2\alpha^2}{H_k}.
\end{equation}

\paragraph{Long recurrences.}
Take a row $F$ using $U$, oriented with coefficient one there. Coefficient $-1$ at $V'$ gives inner product two with $T_i$. With coefficient one the row either continues the recurrence or identifies $U+V'$ with $\pm x$ or $\pm y$. With coefficient zero the restrictions are $U$, $U\pm(x-y)$, $U\pm x$, $U\pm y$. Equal signs on $x,y$ are excluded by $X$. Every such $F$ meets $T_i$ or $T_{i-1}$.

For $i\ge7$ we have $k\ge11$, $F_k\ge89$ and $1.617<F_{k+1}/F_k<1.619$ by the first two cases and addition. Put
\[
 \rho=1.619+1/89+1/(4\cdot89\cdot144).
\]
For an identification, \eqref{projection} is at most $1/2+\rho$ since $|\alpha|\le F_{k+1}+1/2$. The cost is bounded by $25633(1/2+\rho)/\ph^{24}<0.527$, using monotonicity from $H_{11}=25633$. For $U\pm x$ or $U\pm y$ with a fresh label the multiplier is below $7/4$, since $(F_{k-1}+1/2)^2/(F_kF_{k+1}+1/2)<1/4$.

For $U$ or $U\pm(x-y)$ the new determinant is
\[
 H'=2H_k+2F_{k-1}^2=2(F_{2k+1}+1).
\]
This row is orthogonal to $X$. A separate row $R$ meeting $X$ must use exactly one of $x,y$. Its individual multiplier is at most $5/2+1/(2H_k)$, with equality if it avoids $U,V'$. With just one of these two columns, the last term of \eqref{projection} is at most $(F_k+1/2)^2/(F_kF_{k+1}+1/2)<1$. With both columns the multiplier is at most $1/2+\rho$. By the product bound and Binet's formula, the joint cost is at most
\[
 \left(\frac{2(1+\ph^{-46})}{\ph\sqrt5}+\frac{2}{\ph^{24}}\right)
 \frac{5/2+1/(2\cdot25633)}{\ph^2}
 <0.527887<0.528.
\]
Thus after reaching $i=7$ the recurrence would require fresh labels indefinitely.

\section{Two successive identifications}\label{close}
For $2\le i\le6$ test all restrictions to $x,y,U,V'$ as detailed in the appendix. Apart from continuation, only two possibilities remain. One is $U$ or $U\pm(x-y)$, called the single case below. The other is $x=U+V'$ up to exchanging $x,y$. The table uses the weaker cutoff $0.527$ throughout.
\begin{center}
\begin{tabular}{rrrrrr}
\toprule
$i$ & $H_k$ & Single & With $R$ & $x=U+V'$ & Next restriction\\\midrule
2&209&468&1171&469&1198, 1225\\
3&547&1222&3056&1198&3047, 3136\\
4&1429&3196&7991&3095&8100\\
5&3741&8364&20911&8031&21025\\
6&9791&21894&54736&20916&54756\\\bottomrule
\end{tabular}
\end{center}
In the single case the inner product column is that of $U$. Test each possible $R$ meeting $X$ and all three mutual inner products. Only $R$ restricted to $x$ or $y$ alone and orthogonal to $F$ survives, up to signs. The fourth column can also be obtained from
\[
 H_k\left[\left(2+\frac{2f^2}{H_k}\right)
 \left(\frac52+\frac{1}{2H_k}\right)-\frac{f^2}{H_k^2}\right]
 =5F_{2k+1}+6,\qquad f=F_{k-1}.
\]
The residual cross product has magnitude $f/H_k$ by the kernel formula and the vanishing original inner product. Indeed, the difference $x-y$ is orthogonal to every old row, so adding it to $U$ leaves the projection onto the old row space unchanged. None of the five entries is a square, so the square matrix is incomplete. A further multiple contact is excluded by the multiplier $5/2$ in each case. Testing a single contact at every position gives no allowed extension, contradicting connectivity.

After $x=U+V'$ the nonzero restrictions in the last column are $x-y+V'$ and, only for $i=2,3$, $x-y$. Both cannot occur since their mutual product would be two. The old restrictions have rank at most one. There are now $k+1$ rows on $k+2$ columns, so the rank observation excludes any fresh column. Thus $t=k+2=i+6$. The shorter restriction would require a fresh column. Thus the final row is $x-y+V'$.

Only $i=5,6$ remain because $t\ge11$. The recurrence now gives
\[
 x=u_{i+1},\quad y=u_{i+2},\quad M=u_{i+3},\qquad
 (F_{i+4}-1)a=(F_{i+3}+2)d .
\]
Indeed $u_j=F_{j+1}a-F_jd$ and $M=a+2d$. All values are integral combinations of $a,d$, so $\gcd(a,d)=1$. At $i=6$ this gives $(a,d)=(2,3)$ and $u_3=0$. Although the final determinant is $234^2$, the solution is inadmissible. At $i=5$ we obtain $(a,d)=(23,33)$ and
\[
 (u_0,\ldots,u_8)=(23,-10,13,3,16,19,35,54,89).
\]
Taking absolute values and including $d=33$ and $N=56$ gives $W$. Conversely these labels are distinct, primitive and free of doublings. The ten additive rows annihilate the signed vector and adjoining $S$ gives Gram determinant $145^2$, proving rank ten. This proves Proposition~\ref{target} and completes the induction.

Finally $R_{10}/L_{10}=89/92$ and $R_{11}/L_{11}=145/149$. Each subsequent ratio is a weighted average with positive weights of the two preceding ratios. The four earlier ratios in Section 3 are smaller. This proves Theorem~\ref{main}.

\newpage
\subsection*{A neighboring example below the cutoff}
The cutoff matters. A double identification can occur later if the top sum falls short of $B_t$. In fact the third distinct values at orders twelve and thirteen are $233$ and $378$, respectively.

To see this, set $i=7$, $(a,d)=(57,88)$, $(M,N)=(233,145)$ and take
\[
 (u_0,\ldots,u_{10})=(57,-31,26,-5,21,16,37,53,90,143,233).
\]
With $x=90$ and $y=143$ the absolute labels form
\[
 V_*=\{5,16,21,26,31,37,53,57,88,90,143,145,233\}.
\]
This set is primitive, has no doubling, and has rank twelve. Indeed $D,X,Y,T_1,\ldots,T_7$ and the two closing rows determine the signed coordinates from $a,d$ with the single constraint $88a=57d$. Changing the signs of the negative coordinates turns the equations into additive relations up to row signs. Hence the kernel is a line. The respective maxima of $V_*$ and $P(V_*)$ are $233$ and $378$, exactly one below $B_{12}=234$ and $B_{13}=379$. Integrality proves the claim without asserting uniqueness at the third value.

\appendix
\section{Reproducible finite checks}
We give the search bounds and the local tests here so that the calculations can be repeated from the text. The verification programs are separate from this TeX submission. The induction uses a fixed list of local tests, independent of the order of the set.

\paragraph{Sets.}
For orders six and seven enumerate all subsets of sizes seven and eight of $\{1,\ldots,15\}$ and $\{1,\ldots,22\}$, respectively. Discard doublings and nonprimitive sets, then check rank. This gives two and twenty-five sets. At order eight choose the maximum from $9$ through $35$ and fill in decreasing order, avoiding each selected label's double and half. There are $21\,763\,441$ leaves and 443 admissible sets. To extend a set, try each distinct pair whose sum exceeds the maximum, discard a sum twice an old value, and remove duplicate sets. The new coordinate guarantees the required rank. Deduplicate the increasing tuples after each extension and group them by their final entry.

For the restricted order-nine search choose $m,n$ as in Section 3. Choose two distinct representations of $m$ with summands at most $n$. Choose two distinct rows involving $n$ from its sum representations and $n+(m-n)=m$. Take the union of the labels and fill to ten below $n$, again excluding doublings. Overlap between the choices is permitted. This gives $179\,163\,291$ leaves with multiplicity and no admissible set. In both searches check the gcd, list all internal sums and test rank modulo $257$. Hadamard's inequality bounds each relevant minor by $3^{9/2}<257$, so this rank test is exact. The separate check for orders six and seven uses modulus $101>3^{7/2}$.

\paragraph{Local tests.}
For a Gram matrix $G$ and a proposed long row with inner product column $w$, compute
\[
 \det\begin{pmatrix}G&w\\w^T&3\end{pmatrix}.
\]
For an unrestricted contact test enumerate $w$ in $\{-1,0,1\}^k$ with any specified entries fixed. For a restriction test enumerate coefficients on the named old columns in $\{-1,0,1\}$ with one to three nonzeros. Fill unused positions with fresh labels for the purpose of the diagonal three. On ordinary positive labels allow at most two positive entries and at most one negative entry in the original additive orientation. On signed labels allow either sign and identify opposite rows. Compute $w$ and reject entries of magnitude greater than one. Only when $w\ne0$ is the cost cutoff applied. For two proposed rows allow all three possible mutual inner products unless fixed by their supports. These conventions can retain unrealizable rows and do not require an assumption that a shared column gives a nonzero inner product.

For the tables, integer elimination and the lower bound $1.618033988<\ph$ suffice. A second calculation uses rational elimination in reverse order with the stronger cutoff $0.528$. The resulting integer lower bound for $H_k$ is
\[
 1+\left\lfloor\frac{33(F_{2k}+2F_{2k-1})+
 \lfloor33F_{2k}\sqrt5\rfloor}{125}\right\rfloor .
\]
This follows from the formula for $\ph^{2k}$ and uses an integer square root. In particular it excludes the value $3047$ at size nine and $54736$ at size twelve. Both candidates are retained in the weaker table and excluded by subsequent arguments. For a separate check, close the recurrence with $x=U+V'$ and $y=x+V'$ for each $2\le i\le7$. Delete each column of the additive matrix in turn, take the resulting determinants with alternating signs and divide by their gcd. This recovers the primitive kernel vector up to sign. In particular, for $i=5,6,7$ the absolute determinants after adjoining $S$ are $145,234,378$ and the gcds of the additive maximal minors are $1,18,1$.

\paragraph{Additional checks in version 2.}
The companion script \texttt{revision.py} compares both path factors and the bounds in \eqref{proper} and \eqref{sharp} using rational endpoints for $\ph$. It checks both signs at orders eight and ten, the distinct integer cutoffs in Section~4 and the long-recurrence margin. These comparisons supplement the local enumeration.

\paragraph{Disclosure.}
OpenAI's ChatGPT generated the arguments, text and verification programs under the author's direction. These internal checks do not constitute independent peer review or formal verification. The first-maximum theorem and the determinant reduction rules are used from the companion manuscript.

\end{document}